\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Short answers to four questions on degrees, distances and eigenvalues of graphs},
pdfauthor={Dylan Ireland}}

\calclayout

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\Mad}{\operatorname{Mad}}
\newcommand{\LL}{\mathcal L}
\newcommand{\NA}{\mathcal A}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\file}[1]{\texttt{#1}}

\title[Short answers to four questions on graphs]{Short answers to four questions on degrees, distances\\ and
eigenvalues of graphs}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
We answer four published questions, each in a section that can be read alone. (1) Caro and Tuza asked for the largest
product of the maximum average degrees of a graph with $n$ vertices and its complement. Only a complete graph $K_x$
with isolated vertices and its complement attain it, where $x$ is about $n/\sqrt3$. The same proof gives the extremal
graphs for the sum, another problem in their paper. (2) Hafeez and Farooq conjectured that the path has the largest
inverse sum indeg energy of all trees with $n$ vertices. This is true only for $n\le6$ and $n=8$. That it is false, first for $n=7$, was shown before by Patel; the complete answer is new. (3) Antunovi\'c,
Kokan, Vojkovi\'c and Vuki\v{c}evi\'c conjectured that the largest exponentially weighted transmission in a connected
graph is at least that of the cycle. We prove this for every decreasing function of the distance, with equality only
for paths and cycles. (4) Kannan, Kumar and Pragada conjectured that a connected gain graph is balanced if its
normalized Laplacian has the same spectral radius as that of the underlying graph. We find all counterexamples with
four vertices, the smallest possible number.
\end{abstract}

\maketitle

\section{Introduction}

This paper answers four questions from four papers. They ask for the graphs that make some number as large or as small as
possible, or what follows if two numbers agree. The numbers are made from the degrees of the vertices, from distances, or
from eigenvalues. Table~\ref{tab:questions} lists the questions in the order of the sections. Every section can be
read alone. It contains the definitions, the question with its source, the answer, a complete proof, and what was
known before.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lp{3.6cm}p{5.6cm}p{4.3cm}@{}}
\toprule
& Source & Question & Answer\\
\midrule
2 & Caro, Tuza \cite{CT}, Problems 46 and 50
  & Which graphs with $n$ vertices have the largest product, and which have the largest sum, of $\Mad(G)$ and
    $\Mad(\overline G)$?
  & In both cases only one $K_x$, or two for some $n$, with $n-x$ isolated vertices, and its complement\\[3pt]
3 & Hafeez, Farooq \cite{HF}, Conjecture 4.10
  & Does the path have the largest inverse sum indeg energy of all trees with $n$ vertices?
  & Only for $n\le6$ and $n=8$\\[3pt]
4 & Antunovi\'c, Kokan, Vojkovi\'c, Vuki\v{c}evi\'c \cite{AKVV}, Conjecture 5
  & Is the largest value of $\sum_{v\ne u}d(u,v)\lambda^{d(u,v)}$ at least its value for the cycle, if
    $0<\lambda<\frac12$?
  & Yes, with equality only for $P_n$ and $C_n$\\[3pt]
5 & Kannan, Kumar, Pragada \cite{KKP}, Conjecture 4.7
  & Is a connected gain graph $\Phi$ on $G$ balanced if $\LL(\Phi)$ and $\LL(G)$ have the same spectral radius?
  & No. Four vertices are enough, and three are not\\
\bottomrule
\end{tabular}
\medskip
\caption{The four questions. The numbers on the left are those of the sections.}\label{tab:questions}
\end{table}

Patel \cite{Patel} was the first to refute the conjecture on the inverse sum indeg energy. That solution of August 2026 has the same counterexample
with seven vertices and the same family of trees for $n=3k+4$. The first version of this paper did not know it. Section~\ref{sec:isi} says what is
new here: the answer for every $n$.

Two of the four guesses are right and two are wrong. In two sections we prove more than was asked: the proof in
Section~\ref{sec:mad} answers two questions at once, and the theorem in Section~\ref{sec:dist} holds for all
decreasing functions of the distance. In Section~\ref{sec:gain} we find all counterexamples with the smallest number
of vertices.

Graphs are finite and have no loops and no multiple edges, unless something else is said. We write $P_n$, $C_n$ and
$K_n$ for the path, the cycle and the complete graph with $n$ vertices, $\overline G$ for the complement of $G$, $d_v$
for the degree of a vertex $v$, and $d(u,v)$ for the distance of two vertices.

One statement of the paper depends on a computation. In Section~\ref{sec:isi} the trees with at most $8$ vertices, and
one tree with $n$ vertices for every $n$ from $9$ to $96$, are compared with the path by a program that works with
whole numbers and has no rounding errors. All other proofs are complete without programs. Section~\ref{sec:programs}
describes the programs that accompany the paper. They also test the other statements.

\section{The maximum average degree of a graph and its complement}\label{sec:mad}

\subsection{The questions}

Let $|H|$ be the number of vertices and $e(H)$ the number of edges of a graph $H$. The \emph{maximum average degree}
of a graph $G$ is
\[
  \Mad(G)=\max\Bigl\{\frac{2e(H)}{|H|}:\ H\text{ is a subgraph of }G\text{ with }|H|\ge1\Bigr\}.
\]
Caro and Tuza \cite{CT} study the largest sum of the numbers $\Mad(G_1),\dots,\Mad(G_k)$ if the edges of $K_n$ are
distributed among $k$ graphs. For $k=2$ they prove \cite[Theorem 18]{CT} that every graph $G$ with $n\ge3$ vertices
satisfies
\begin{equation}\label{eq:sum}
  \Mad(G)+\Mad(\overline G)\le M(2,n)=n-1+\frac1n\Bigl\lfloor\frac{(n-1)^2}4\Bigr\rfloor ,
\end{equation}
with equality if $G$ consists of a complete graph with $\lfloor(n+1)/2\rfloor$ or $\lceil(n+1)/2\rceil$ vertices and
of isolated vertices. Two of the problems at the end of their paper are the following.

\begin{question}[{\cite[Problem 46]{CT}}]\label{q:product}
Determine $\max\{\Mad(G)\cdot\Mad(\overline G)\}$ over the graphs $G$ of order $n$. In particular, is this quantity
maximized by a pair $G=K_x$, $\overline G=K_n-K_x$, similarly to $\max\{\Mad(G)+\Mad(\overline G)\}$?
\end{question}

\begin{question}[{\cite[Problem 50]{CT}}]\label{q:sum}
Characterize the extremal graphs for $M(2,n)$ determined in Theorem 18.
\end{question}

We quote the extended version of \cite{CT} on arXiv, to which the published one refers. There the authors show that
for $n\to\infty$ the upper limit of $n^{-2}\max\Mad(G)\Mad(\overline G)$ is at most $25/64=0.3906\dots$, and that the
lower limit is at least $2/\sqrt{27}=0.3849\dots$ \cite[Proposition 47]{CT}. The lower bound comes from $G=K_x$ with
$x\approx n/\sqrt3$. For a related parameter, the fractional arboricity, which is the largest value of $e(H)/(|H|-1)$
over the subgraphs with at least two vertices, Lai and Weng \cite{LW} proved inequalities of this kind in 1995, see
also the survey \cite{AHsurvey}.

\subsection{The answer}

For integers $1\le x\le n$ let
\[
  f_n(x)=\frac{(x-1)(n-x)(n+x-1)}n,\qquad M(n)=\max_{1\le x\le n}f_n(x).
\]

\begin{theorem}\label{thm:mad}
Let $G$ be a graph with $n\ge3$ vertices.

\textup{(a)} We have $\Mad(G)\Mad(\overline G)\le M(n)$. Equality holds if and only if $G$ or $\overline G$ consists
of a complete graph $K_x$ and $n-x$ isolated vertices, where $f_n(x)=M(n)$.

\textup{(b)} Equality holds in \eqref{eq:sum} if and only if $G$ or $\overline G$ consists of a complete graph $K_x$
and $n-x$ isolated vertices, where $x=\lfloor(n+1)/2\rfloor$ or $x=\lceil(n+1)/2\rceil$.
\end{theorem}

\begin{proposition}\label{prop:x}
Let $n\ge2$. The largest $x$ with $f_n(x)=M(n)$ is
\[
  x_n=\Bigl\lfloor\frac{7+\sqrt{12n^2-12n+1}}6\Bigr\rfloor .
\]
It is the only one, except when $n(n-1)=y(3y-1)$ for a positive integer $y$. Then $y=x_n-1$, and $y$ and $y+1$ are the
two integers with this property. The exceptions are infinitely many. The first ones are $n=2,21,286,3977,55386$.
Moreover, $M(n)/n^2$ tends to $2/\sqrt{27}$ for $n\to\infty$.
\end{proposition}

For $n=3,\dots,10$ the value of $M(n)$ is $\frac43,\,3,\,\frac{28}5,\,9,\,\frac{90}7,\,18,\,\frac{70}3,\,30$, attained
for $x=2,3,3,4,4,5,6,6$. The first $n\ge3$ with two different extremal cliques are $n=21$, where $x=12$ and $x=13$,
and $n=286$, where $x=165$ and $x=166$.

\subsection{The proof}

\begin{lemma}\label{lem:Mlow}
For $n\ge3$ we have $M(n)\ge\frac18(n-1)(3n-4)$.
\end{lemma}

\begin{proof}
If $n$ is odd, then $8nf_n(\frac{n+1}2)=(n-1)^2(3n-1)=n(n-1)(3n-4)+(n-1)$. If $n$ is even, then $8f_n(\frac
n2+1)=3n(n-2)=(n-1)(3n-4)+(n-4)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mad}]
Let $X$ and $Y$ be sets of vertices such that the graph that $G$ induces on $X$ has the average degree $p=\Mad(G)$ and
the graph that $\overline G$ induces on $Y$ has the average degree $q=\Mad(\overline G)$. Let $a=|X|$ and $b=|Y|$. We
may exchange $G$ and $\overline G$, so let $a\le b$. Clearly $p\le a-1$ and $q\le b-1$.

\medskip
\emph{Case 1: $a+b\le n+1$.} Then $pq\le(a-1)(b-1)\le\frac14(n-1)^2<\frac18(n-1)(3n-4)\le M(n)$, because
$2(n-1)<3n-4$. Also $p+q\le a+b-2\le n-1<M(2,n)$, because $\frac14(n-1)^2\ge1$.

\medskip
Now let $a+b\ge n+2$. Then $X$ and $Y$ have at least $a+b-n\ge2$ common vertices, and a pair of common vertices is an
edge of only one of the two graphs. So the edges of $G$ in $X$ and the edges of $\overline G$ in $Y$ together are at
most as many as the pairs of vertices that lie in $X$ or in $Y$. This gives
\begin{equation}\label{eq:pairs}
  ap+bq\le a(a-1)+b(b-1)-(a+b-n)(a+b-n-1)=n(n-1)-2(n-a)(n-b).
\end{equation}
Solved for $q$, this is
\begin{equation}\label{eq:q}
  q\le2(n-a)-\frac Kb\qquad\text{with}\quad K=n(n+1)-2na+ap .
\end{equation}

\medskip
\emph{Case 2: $a+b\ge n+2$ and $K<0$.} Since $a\le b$, we have $q\le2(n-a)-K/a$, that is,
\[
  p+q\le4n-\Bigl(2a+\frac{n(n+1)}a\Bigr).
\]
We claim that the bracket is at least $\frac75(2n+1)$, or in other words that $10a^2-7(2n+1)a+5n(n+1)\ge0$. This
quadratic polynomial in $a$ has the discriminant $49(2n+1)^2-200n(n+1)=49-4n(n+1)$, which is negative for $n\ge4$. For
$n=3$ the left side is $(2a-5)(5a-12)$, and this is positive for every integer $a$. Hence
$p+q\le4n-\frac75(2n+1)=\frac15(6n-7)$, and therefore $pq\le\frac1{100}(6n-7)^2$. Now
\[
  \frac{(n-1)(3n-4)}8-\frac{(6n-7)^2}{100}=\frac{(3n-1)(n-2)}{200}>0,\qquad
  \frac{5n-6}4-\frac{6n-7}5=\frac{n-2}{20}>0 .
\]
By Lemma~\ref{lem:Mlow} the first inequality gives $pq<M(n)$. Since $M(2,n)\ge\frac14(5n-6)$, the second one gives
$p+q<M(2,n)$.

\medskip
\emph{Case 3: $a+b\ge n+2$ and $K\ge0$.} Since $b\le n$, we have
\begin{equation}\label{eq:qq}
  q\le2(n-a)-\frac Kn=n-1-\frac{ap}n ,
\end{equation}
and equality is possible only if $b=n$ or $K=0$.

For the sum we get $p+q\le n-1+\frac1n\,p(n-a)\le n-1+\frac1n(a-1)(n-a)$. The integers $a-1$ and $n-a$ have the sum
$n-1$. So their product is at most $\lfloor\frac14(n-1)^2\rfloor$, and $p+q\le M(2,n)$. If equality holds, then $a$ is
$\lfloor\frac12(n+1)\rfloor$ or $\lceil\frac12(n+1)\rceil$. Then $n-a>0$, and it follows that $p=a-1$.

For the product we may assume that $p>0$. Let $x=\lceil p\rceil+1$. Then $x-2<p\le x-1$, and $2\le x\le a$ because
$p\le a-1$. By \eqref{eq:qq},
\begin{equation}\label{eq:psi}
  pq\le p\Bigl(n-1-\frac{ap}n\Bigr)\le\psi(p)\qquad\text{with}\quad\psi(t)=(n-1)t-\frac{xt^2}n .
\end{equation}
The function $\psi$ increases for $0\le t\le\frac{n(n-1)}{2x}$. If $2x(x-1)\le n(n-1)$, then $p\le
x-1\le\frac{n(n-1)}{2x}$, and
\[
  pq\le\psi(p)\le\psi(x-1)=\frac{(x-1)\bigl(n(n-1)-x(x-1)\bigr)}n=f_n(x)\le M(n).
\]
Let $2x(x-1)>n(n-1)$. The largest value of $\psi$ is $\frac{n(n-1)^2}{4x}$. We show that
\begin{equation}\label{eq:large}
  2n(n-1)<x(3n-4).
\end{equation}
Then $pq\le\frac{n(n-1)^2}{4x}<\frac18(n-1)(3n-4)\le M(n)$ by Lemma~\ref{lem:Mlow}. For $n=3$ we have $x\ge3$, and
\eqref{eq:large} is true. Let $n\ge4$, and suppose that $x(3n-4)\le2n(n-1)$. Then $(x-1)(3n-4)\le2n^2-5n+4$, and
therefore
\[
  2x(x-1)(3n-4)^2\le4n(n-1)(2n^2-5n+4)\le n(n-1)(3n-4)^2,
\]
because $(3n-4)^2-4(2n^2-5n+4)=n(n-4)\ge0$. This contradicts $2x(x-1)>n(n-1)$. So \eqref{eq:large} is true, and the
bound in (a) is proved. If $pq=M(n)$, then we are in the case $2x(x-1)\le n(n-1)$, and there is equality everywhere.
So $f_n(x)=M(n)$, which is positive, hence $1<x<n$. Since $\psi$ is strictly increasing up to $x-1$, we have $p=x-1$.
By \eqref{eq:psi} we have $a=x$, and there is equality in \eqref{eq:qq}.

\medskip
\emph{Equality.} We have seen that equality in the bound for the sum or for the product is possible only in Case 3,
with equality in \eqref{eq:qq}, and only if $p=a-1$ and $1<a<n$, where $a$ is one of the numbers $x$ in (b) or in (a).
Then $X$ induces a complete graph in $G$, and $K=n(n+1)-2na+a(a-1)=(n-a)(n-a+1)>0$. So $b=n$, and \eqref{eq:qq} says
that $\overline G$ has $\frac12nq=\frac12n(n-1)-\frac12a(a-1)$ edges. Hence $G$ has $\frac12a(a-1)$ edges. These are
the edges in $X$, and $G$ consists of $K_a$ and $n-a$ isolated vertices.

Conversely, let $G$ consist of $K_x$ and $n-x$ isolated vertices, where $1<x<n$. Then $\Mad(G)=x-1$, and
$\Mad(\overline G)$ is at least the average degree of $\overline G$, which is
$\frac1n\bigl(n(n-1)-x(x-1)\bigr)=\frac1n(n-x)(n+x-1)$. So the product is at least $f_n(x)$, and the sum is at least
$n-1+\frac1n(x-1)(n-x)$. For the numbers $x$ in the theorem these are the upper bounds.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:x}]
A short computation gives $n\bigl(f_n(x+1)-f_n(x)\bigr)=n^2-n-(3x^2-x)$. Since $3x^2-x$ increases for $x\ge1$, the
function $f_n$ increases as long as $3x^2-x<n^2-n$, and decreases as soon as $3x^2-x>n^2-n$. Let $y$ be the largest
integer with $3y^2-y\le n^2-n$. Then $y\ge1$, and $y+1$ is the largest integer at which $f_n$ is maximal. The integer
$y$ is another one if $3y^2-y=n^2-n$, and otherwise there is no other one. Solving the quadratic inequality we get
$y=\bigl\lfloor\frac16(1+\sqrt{12n^2-12n+1})\bigr\rfloor=x_n-1$.

With $u=6y-1$ and $v=2n-1$ the equation $3y^2-y=n^2-n$ becomes $u^2-3v^2=-2$. If $(u,v)$ is a solution with
$u\equiv5\pmod6$ and odd $v$, then so is $(7u+12v,4u+7v)$. Starting from $(5,3)$, that is $y=1$ and $n=2$, we get
infinitely many exceptions. The first ones were found by trying all $n$ up to $60000$. Finally, $x_n/n\to1/\sqrt3$,
and so $M(n)/n^2\to\frac1{\sqrt3}\bigl(1-\frac13\bigr)=2/\sqrt{27}$.
\end{proof}

With a positive integer $y$ the equation $n(n-1)=y(3y-1)$ says that the triangular number $\frac12n(n-1)$ is also a
pentagonal number, such as $210$ for $n=21$ and $40755$ for $n=286$.

\section{The inverse sum indeg energy of trees}\label{sec:isi}

\subsection{The question}

The \emph{inverse sum indeg matrix} $S(G)$ of a graph $G$ has a row and a column for every vertex. The entry for two
adjacent vertices $u$ and $v$ is $d_ud_v/(d_u+d_v)$, and all other entries are $0$. The sum $E(G)$ of the absolute
values of its eigenvalues is the \emph{inverse sum indeg energy}, or ISI energy, of $G$. It was introduced by Zangi,
Ghorbani and Eslampour \cite{ZGE}. Hafeez and Farooq \cite{HF} proved bounds for it and stated, on the basis of
numerical tests, the following conjecture. In the published version it is Conjecture 1.

\begin{conjecture}[Hafeez and Farooq {\cite[Conjecture 4.10]{HF}}]\label{conj:isi}
Among all trees with $n\ge2$ vertices, the tree with minimal ISI energy is the star and the tree with maximal ISI
energy is the path $P_n$.
\end{conjecture}

The statement about the star was proved by Hatefi, Abdollahzadeh Ahangar, Khoeilar and Sheikholeslami \cite{HAKS}. We
settle the statement about the path.

The statement about the path was refuted first by Patel \cite{Patel}, in a solution posted on MathDB in August 2026, which we did not know when we
found our proof. It contains the tree $A_7$ below with the exact comparison of the energies of $A_7$ and $P_7$, the trees $A_n$ for $n=3k+4$ (called
$C_k$ there), the reduction of their spine and legs to blocks of order three, and a proof of $E(A_{3k+4})>E(P_{3k+4})$ for all sufficiently large even $k$.
New here are the trees for the other two residue classes of $n$ modulo $3$, sharper estimates, and the comparison of finitely many trees with
a program. Together they show for every $n$ whether the path is the best tree, and they give the limits in Theorem~\ref{thm:isi}.

For $n\ge7$ let $k=\lfloor(n-4)/3\rfloor$ and $r=n-4-3k$, so that $r\in\{0,1,2\}$. The tree $A_n$ consists of a path
$u_1u_2\cdots u_k$, the \emph{spine}, and of paths that we call legs and that are joined to the spine by an edge at
one of their ends. There is a leg with two vertices at every $u_i$, a second leg with two vertices at $u_k$, and one
more leg with $2+r$ vertices at $u_1$. If $k=1$, then $u_1$ has three legs. The tree has $k+2k+2+(2+r)=n$ vertices,
see Figure~\ref{fig:tree}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw (-2.8,0) -- (7,0);
\draw[dashed] (-4.2,0) -- (-2.8,0);
\foreach \x in {0,1.4,2.8,4.2} \draw (\x,0) -- (\x,-2);
\foreach \x in {-2.8,-1.4,0,1.4,2.8,4.2,5.6,7} \fill (\x,0) circle (2pt);
\foreach \x in {0,1.4,2.8,4.2} {\fill (\x,-1) circle (2pt); \fill (\x,-2) circle (2pt);}
\draw[fill=white] (-4.2,0) circle (2pt);
\node[above] at (0,0.05) {$u_1$};
\node[above] at (1.4,0.05) {$u_2$};
\node[above] at (2.8,0.05) {$u_3$};
\node[above] at (4.2,0.05) {$u_4$};
\node[above] at (0.7,0) {$\frac32$};
\node[above] at (4.9,0) {$\frac65$};
\node[above] at (6.3,0) {$\frac23$};
\node[right] at (4.2,-0.5) {$\frac65$};
\node[right] at (4.2,-1.5) {$\frac23$};
\node[above] at (-3.5,0.05) {$r$ more};
\end{tikzpicture}
\caption{The tree $A_n$ for $k=4$, that is, for $n=16+r$, with some of the entries of $S(A_n)$.}\label{fig:tree}
\end{figure}

\begin{theorem}\label{thm:isi}
Let $n\ge2$. The path $P_n$ has the largest ISI energy among all trees with $n$ vertices if and only if $n\le6$ or
$n=8$, and for these $n$ no other tree has this energy. We have $E(A_n)>E(P_n)$ for $n=7$ and for all $n\ge9$.
Moreover,
\[
  \lim_{n\to\infty}\frac{E(P_n)}n=\frac4\pi=1.2732\dots,\qquad \liminf_{n\to\infty}\frac{E(A_n)}n>1.2948 .
\]
\end{theorem}

All vertices of the spine have degree $3$. So the entries of $S(A_n)$ are $\frac32$ for the edges of the spine and
$\frac65$ for the edges between the spine and the legs. In a leg the entry of the last edge is $\frac23$, and all
other entries are $1$. In $S(P_n)$ with $n\ge4$ the entries of the two edges at the ends are $\frac23$, and all others
are $1$.

The case $n=7$ can be done by hand, and Patel \cite{Patel} did it first. The tree $A_7$ has a vertex $u_1$ with three legs of two vertices. In a suitable
order of the vertices $S(A_7)$ has the blocks $0,N$ in the first rows and $N^T,0$ in the last rows, where the rows of
$N$ belong to the three neighbors of $u_1$. Then $NN^T=\frac49I+\frac{36}{25}J$, where $J$ is the $3\times3$ matrix
with all entries $1$. The eigenvalues of $NN^T$ are $\frac49,\frac49$ and $\frac49+\frac{108}{25}=\frac{1072}{225}$.
The energy is twice the sum of their square roots. For the path the squares of the positive eigenvalues are the roots
of $y^3-\frac{44}9y^2+\frac{475}{81}y-\frac{104}{81}=\bigl(y-\frac{13}9\bigr)\bigl(y^2-\frac{31}9y+\frac89\bigr)$.
This gives
\[
  E(A_7)=\frac{40+8\sqrt{67}}{15}=7.0321\dots\;>\;E(P_7)=\frac23\Bigl(\sqrt{13}+\sqrt{31+12\sqrt2}\Bigr)=7.0210\dots
\]

\subsection{Forests with weights}

For a real symmetric matrix $B$ let $\norm B$ be the sum of the absolute values of its eigenvalues. This is a norm,
because $\norm B$ is the largest value of the trace of $BZ$ over all symmetric matrices $Z$ with eigenvalues in
$[-1,1]$. If $U$ is orthogonal, then $\norm{UBU^T}=\norm B$.

\begin{lemma}\label{lem:convex}
Let $T$ be a forest. For real numbers $w_e$, one for every edge $e$ of $T$, let $T_w$ be the symmetric matrix with the
entry $w_e$ for the edge $e$ and $0$ elsewhere. Then $\norm{T_w}$ is a convex function of the vector $w$ and depends
only on the absolute values $|w_e|$. In particular, $\norm{T_w}$ does not increase if some of the numbers $|w_e|$ are
made smaller, and it does not increase if some edges are removed.
\end{lemma}

\begin{proof}
A norm is convex, and $T_w$ depends linearly on $w$. Let $e$ be an edge. If we remove $e$, then a component of $T$
falls into two parts. Let $U$ be the diagonal matrix with the entry $-1$ for the vertices of one of these parts and
$1$ for all other vertices. Then $UT_wU$ differs from $T_w$ only in the sign of $w_e$. So $\norm{T_w}$ is an even
function of every single $w_e$. An even convex function of one variable does not decrease on $[0,\infty)$. Removing an
edge means that its weight becomes $0$.
\end{proof}

How the energy of a graph changes if edges are deleted was studied by Day and So \cite{DaySo}, with an inequality for
singular values.

\subsection{The path}

Let $W_n$ be the adjacency matrix of $P_n$. Its eigenvalues are $2\cos\frac{i\pi}{n+1}$ for $1\le i\le n$, so
$\norm{W_n}=2\sigma_n$ with
\[
  \sigma_n=\sum_{i=1}^n\Bigl|\cos\frac{i\pi}{n+1}\Bigr| .
\]
Let $t=\frac{\pi}{2(n+1)}$. The well known sum $1+2\sum_{i=1}^m\cos(2it)=\frac{\sin((2m+1)t)}{\sin t}$ with $m=\lfloor
n/2\rfloor$ gives $\sigma_n=\frac1{\sin t}-1$ for even $n$ and $\sigma_n=\cot t-1$ for odd $n$. For $0<t\le1$ we have
$\cot t\ge\frac1t-\frac t2$, because $\cos t\ge1-\frac{t^2}2$ and $\sin t\le t$, and we have $\frac1{\sin
t}\le\frac1t+\frac t5$, because $\sin t\ge t(1-\frac{t^2}6)$ and $(1+\frac{t^2}5)(1-\frac{t^2}6)\ge1$. Hence
\begin{equation}\label{eq:cn}
  \frac{2(n+1)}\pi-1-\frac\pi{4(n+1)}\le \sigma_n\le\frac{2(n+1)}\pi-1+\frac\pi{10(n+1)} .
\end{equation}
For $n\ge3$ the matrix $S(P_n)$ is $\frac23W_n+\frac13W_n'$, where $W_n'$ arises from $W_n$ if the two edges at the
ends are removed. Then $\norm{W_n'}=2\sigma_{n-2}$, and the triangle inequality gives
\begin{equation}\label{eq:pathup}
  E(P_n)\le\frac43\sigma_n+\frac23\sigma_{n-2} .
\end{equation}
On the other hand $E(P_n)\ge2\sigma_{n-2}$ by Lemma~\ref{lem:convex}. With \eqref{eq:cn} it follows that
$E(P_n)/n\to4/\pi$.

\subsection{The spine and its legs}

Let $B_k$ be the matrix with $3k$ rows that we get from $S(A_n)$ if we keep only the spine and one leg with two
vertices at every vertex of the spine.

\begin{lemma}\label{lem:spine}
We have $\norm{B_k}\ge\frac{121}{40}k-\frac38+\frac{27}{20}\sigma_k$ for all $k\ge1$.
\end{lemma}

\begin{proof}
For real $c$ let
\[
  M(c)=\begin{pmatrix}3c&\frac65&0\\[2pt]\frac65&0&\frac23\\[2pt]0&\frac23&0\end{pmatrix},\qquad
  q(c)=\frac{53-33c+15c^2}{40}.
\]
The matrix $B_k$ consists of $3\times3$ blocks, one row of blocks for every vertex of the spine. The blocks on the
diagonal are $M(0)$. The blocks next to the diagonal have the entry $\frac32$ in the upper left corner and $0$
elsewhere. If we diagonalize the adjacency matrix $W_k$ of the spine by an orthogonal matrix and do the same with the
blocks, then $B_k$ becomes a matrix with the diagonal blocks $M(c_i)$, where $c_i=\cos\frac{i\pi}{k+1}$ and $1\le i\le
k$, and zeros elsewhere. So $\norm{B_k}=\sum_i\norm{M(c_i)}$. If we change the signs of the second row and the second
column of $M(-c)$, we get $-M(c)$. So $\norm{M(-c)}=\norm{M(c)}$.

Let $0\le c\le1$. We claim that $M(c)$ has an eigenvalue that is at most $-q(c)$. Since the sum of the eigenvalues of
$M(c)$ is $3c$, it follows that $\norm{M(c)}\ge3c+2q(c)$. We have $\sum_ic_i^2=\frac{k-1}2$, because the trace of
$W_k^2$ is $2(k-1)$. Hence
\[
  \norm{B_k}\ge\sum_{i=1}^k\Bigl(\frac{53}{20}+\frac{27}{20}|c_i|+\frac34c_i^2\Bigr)
  =\frac{53}{20}k+\frac{27}{20}\sigma_k+\frac38(k-1),
\]
and this is the lemma. It remains to prove the claim. The characteristic polynomial of $M(c)$ is
\[
  \det(zI-M(c))=z^3-3cz^2-\frac{424}{225}z+\frac43c .
\]
It tends to $-\infty$ for $z\to-\infty$, so it is enough to show that it is positive for $z=-q(c)$. Its value there,
multiplied by $576000$, is
\[
  R(c)=98315-658389c+1488876c^2-1153197c^3+306180c^4-42525c^5-30375c^6 .
\]
On $[0,1]$ we have $c^5\le c^4$ and $c^6\le c^4$, and therefore
\begin{align*}
  R(c)&\ge98315-658389c+1488876c^2-1153197c^3+233280c^4\\
  &=\Bigl(c-\frac7{20}\Bigr)^2Q(c)+4312.35875+31.8225\,c
\end{align*}
with $Q(c)=767368.5-989901c+233280c^2$. The polynomial $Q$ decreases on $[0,1]$, and $Q(1)=10747.5$ is positive. So
$R(c)>0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:isi}}

\emph{The case $n\ge97$.} Then $k\ge31$. We remove from $A_n$ the edge between $u_1$ and the leg with $2+r$ vertices,
and the edge between $u_k$ and one of its legs with two vertices. What is left are the graph of $B_k$ and two paths.
The first path has two vertices and the entry $\frac23$, so its norm is $\frac43$. The second one has the entries
$\frac23$, or $1,\frac23$, or $1,1,\frac23$, for $r=0,1,2$. Its norm is
\[
  \tau_0=\frac43,\qquad\tau_1=\frac{2\sqrt{13}}3,\qquad\tau_2=\frac{2\sqrt{34}}3 .
\]
For $r=2$ this holds because the squares $y$ and $y'$ of the two positive eigenvalues satisfy $y+y'=\frac{22}9$ and
$yy'=\frac49$, so that $(\sqrt y+\sqrt{y'})^2=\frac{34}9$. Lemmas~\ref{lem:convex} and~\ref{lem:spine} give
\begin{equation}\label{eq:Alow}
  E(A_n)\ge\frac{121}{40}k-\frac38+\frac{27}{20}\sigma_k+\frac43+\tau_r .
\end{equation}
We insert the lower bound for $\sigma_k$ from \eqref{eq:cn}, and we insert the upper bounds for $\sigma_n$ and
$\sigma_{n-2}$ in \eqref{eq:pathup}. With $n=3k+4+r$ we get
\begin{equation}\label{eq:diff}
  E(A_n)-E(P_n)\ge\Bigl(\frac{121}{40}-\frac{93}{10\pi}\Bigr)k+\frac{193}{120}-\frac{439+120r}{30\pi}+\tau_r-\varepsilon
\end{equation}
with
\[
  \varepsilon=\frac{27\pi}{80(k+1)}+\frac\pi{15}\Bigl(\frac2{n+1}+\frac1{n-1}\Bigr)<0.04 .
\]
The number in front of $k$ is larger than $0.0647$, so the first term is larger than $2$. The terms between it and
$\varepsilon$ have the sum $-1.716\dots$, $-1.919\dots$ and $-1.708\dots$ for $r=0,1,2$. So the difference is
positive. If we divide \eqref{eq:Alow} by $n$, we see that the lower limit of $E(A_n)/n$ is at least
$\frac13\bigl(\frac{121}{40}+\frac{27}{10\pi}\bigr)=1.29481\dots$

\medskip
\emph{The case $n\le96$.} For $n\le3$ there is only one tree. For $n=7$ we have seen that $E(A_7)>E(P_7)$. The rest is
a finite computation with the program \file{isi\_energy.py}. It considers all trees with $4$ to $8$ vertices, which
are $2,3,6,11$ and $23$ trees, and the trees $P_n$ and $A_n$ for $9\le n\le96$. For a rational number $z$, the number
of eigenvalues of $S(T)$ above $z$ is found by eliminating the vertices of $zI-S(T)$ from the leaves to a root. By
Sylvester's law of inertia it is the number of negative pivots, if no pivot is $0$. This is done in whole numbers, so
there is no rounding. In this way every positive eigenvalue is enclosed in an interval of length $2\cdot10^{-7}$, and
the energy is enclosed between two rational numbers, because the spectrum of a tree is symmetric. Floating point
numbers are used only to guess the intervals. The result is that the path is the only tree with the largest energy for
$n=4,5,6,8$, and that $E(A_n)-E(P_n)>0.007$ for $9\le n\le96$. The smallest difference occurs for $n=9$.
Table~\ref{tab:isi} shows some values. This completes the proof.\qed

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$n$ & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 20 & 100\\
\midrule
$E(P_n)$ & 7.0211 & 8.4109 & 9.5780 & 10.9529 & 12.1325 & 13.4959 & 14.6853 & 23.6730 & 125.5170\\
$E(A_n)$ & 7.0322 & 8.4005 & 9.5852 & 11.0410 & 12.2073 & 13.5819 & 14.8620 & 24.0023 & 128.1332\\
\bottomrule
\end{tabular}
\medskip
\caption{Energies of the path and of the tree $A_n$, rounded.}\label{tab:isi}
\end{table}

\subsection{Remarks}

The proof of Lemma~\ref{lem:spine} loses little. Numerically $E(A_n)/n$ tends to $1.3013\dots$, which is the mean of
$\frac13\norm{M(\cos\theta)}$ over all angles $\theta$. In floating point computations with all trees with at most
$16$ vertices, $A_n$ had the largest energy for $n=7$ and for $9\le n\le16$ except $n=15$. We do not claim that it is
the best tree in general.

Let $\eta(n)$ be the largest ISI energy of a tree with $n$ vertices. If we join two trees by an edge, then two degrees
grow. The number $d_ud_v/(d_u+d_v)$ increases with $d_u$, so no entry of the matrix becomes smaller, and
Lemma~\ref{lem:convex} gives $\eta(m+n)\ge\eta(m)+\eta(n)$. Moreover, $E(T)\le4(n-1)$ for every tree $T$ with $n$
vertices. To see this, choose a root. The entry of the edge from $v$ to its parent is less than $d_v$, a single edge
with the entry $w$ has the norm $2w$, and the degrees have the sum $2(n-1)$. So $\eta(n)/n$ converges by the lemma of
Fekete. We do not know the limit.

\section{Sums of a decreasing function of the distance}\label{sec:dist}

\subsection{The question}

Let $G$ be a connected graph with $n$ vertices. The transmission of a vertex $u$ is the sum of its distances to all
vertices. Antunovi\'c, Kokan, Vojkovi\'c and Vuki\v{c}evi\'c \cite{AKVV} consider the weighted form
\[
  t_\lambda(u)=\sum_{v\ne u}d(u,v)\,\lambda^{d(u,v)}\qquad(0<\lambda<1)
\]
and the largest value $Mt_\lambda(G)=\max_ut_\lambda(u)$. All vertices of the cycle $C_n$ have the same value, namely
\[
  \mathrm{cyc}_\lambda(n)=\sum_{j=1}^{n-1}\lceil j/2\rceil\,\lambda^{\lceil j/2\rceil}.
\]

\begin{conjecture}[{\cite[Conjecture 5]{AKVV}}]\label{conj:dist}
For each graph $G$ with $n\ge3$ vertices and for $\lambda\in(0,\frac12)$ it holds that $\mathrm{cyc}_\lambda(n)\le
Mt_\lambda(G)$. The equality holds for a cycle.
\end{conjecture}

The authors proved this for $2$-connected graphs \cite[Remark 3]{AKVV}. In Table 1 of the published version the lower
bound for $Mt_\lambda$ is still called an open problem.

A remark on the formula is necessary. In \cite{AKVV} the left side is written in closed form. For odd $n$ this form is
equal to $\mathrm{cyc}_\lambda(n)$. For even $n$ it is too large. For example, for $n=4$ and $\lambda=\frac14$ it
gives $\frac79$, whereas $Mt_\lambda(C_4)=\frac58$ and $Mt_\lambda(K_4)=\frac34$. The sums in the proof \cite[Lemma
6]{AKVV} are right, and the last sentence of the conjecture shows what is meant. The correct closed form for even $n$
is
\[
  \mathrm{cyc}_\lambda(n)=\frac n2\lambda^{n/2}+\frac{2\lambda-n\lambda^{n/2}+(n-2)\lambda^{n/2+1}}{(1-\lambda)^2} .
\]

\subsection{The answer}

\begin{theorem}\label{thm:dist}
Let $n\ge3$, let $f:\{1,\dots,n-1\}\to\mathbb R$ be a nonincreasing function, and let $G$ be a connected graph with
$n$ vertices. For a vertex $u$ let $F(u)=\sum_{v\ne u}f(d(u,v))$, and let $\mathrm{cyc}_f(n)=\sum_{j=1}^{n-1}f(\lceil
j/2\rceil)$, which is the value of $F$ for every vertex of $C_n$.

\textup{(a)} Every vertex $u$ of least eccentricity satisfies $F(u)\ge\mathrm{cyc}_f(n)$.

\textup{(b)} If $f$ is strictly decreasing, then $\max_uF(u)=\mathrm{cyc}_f(n)$ if and only if $G$ is $P_n$ or $C_n$.
\end{theorem}

The eccentricity of $u$ is the largest distance from $u$ to a vertex. For $f(i)=i\lambda^i$ with $0<\lambda<\frac12$
we have $f(i+1)/f(i)=\lambda(i+1)/i\le2\lambda<1$. So Conjecture~\ref{conj:dist} is true, and equality holds only for
paths and cycles. For $\lambda=\frac12$ part (a) is still true. For $\lambda>\frac12$ the inequality fails for the
complete graphs $K_4$ and $K_5$, since $3\lambda<2\lambda+2\lambda^2$ and $4\lambda<2\lambda+4\lambda^2$. For
$f(i)=-i$ the theorem says that the smallest transmission in a connected graph with $n$ vertices is at most that of
the cycle, with equality only for $P_n$ and $C_n$. Zelinka \cite[Theorem 4]{Ze} proved the inequality for trees in 1968, and for
other connected graphs it follows if one takes a spanning tree. With the case of equality it is a theorem of Aouchiche and Hansen
\cite{AHprox}. Theorem~\ref{thm:dist} also
applies to $f(i)=1/i$ and to $f(i)=2^{-i}$.

\subsection{The proof}

For $j\ge1$ let $N_j(u)$ be the number of vertices $v\ne u$ with $d(u,v)\le j$, and let $L_j(u)$ be the set of
vertices at distance $j$ from $u$. Let $m_j=\min(2j,n-1)$, which is the value of $N_j$ for every vertex of $C_n$.
Summation by parts gives
\begin{equation}\label{eq:abel}
  F(u)=(n-1)f(n-1)+\sum_{j=1}^{n-2}\bigl(f(j)-f(j+1)\bigr)N_j(u).
\end{equation}
All coefficients $f(j)-f(j+1)$ are nonnegative. We call a vertex $v$ \emph{good} if $N_j(v)\ge m_j$ for all $j$. So
$F(v)\ge\mathrm{cyc}_f(n)$ for every good vertex. We call a good vertex $v$ \emph{very good} if $N_j(v)>m_j$ for some
$j$. Then $j\le n-2$, and if $f$ is strictly decreasing, then $F(v)>\mathrm{cyc}_f(n)$.

\begin{proof}[Proof of \textup{(a)}]
Let $r$ be the eccentricity of $u$. We claim that $|L_i(u)|\ge2$ for $1\le i<r$. Suppose that $w$ is the only vertex
in $L_i(u)$, where $1\le i<r$, and let $u'$ be the neighbor of $u$ on a shortest path from $u$ to $w$. We show that
$u'$ has at most the distance $r-1$ to every vertex $v$. This is impossible, because $r$ is the least eccentricity. We
have $d(u',w)=i-1$. If $d(u,v)>i$, then a shortest path from $u$ to $v$ passes through $L_i(u)$ and so through $w$.
Hence $d(u',v)\le(i-1)+(d(u,v)-i)\le r-1$. If $d(u,v)<i$, then $d(u',v)\le1+(i-1)\le r-1$. This proves the claim. So
$N_j(u)\ge2j$ for $j<r$, and $N_j(u)=n-1$ for $j\ge r$. Hence $u$ is good.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
In a path and in a cycle there are at most two vertices at distance $j$ from a given vertex, so $N_j(v)\le m_j$ and
$F(v)\le\mathrm{cyc}_f(n)$ for all $v$. With (a) it follows that $\max_uF(u)=\mathrm{cyc}_f(n)$.

Now let $f$ be strictly decreasing and $\max_uF(u)=\mathrm{cyc}_f(n)$. Then no vertex is very good. If $n=3$, then $G$
is $P_3$ or $C_3$. Let $n\ge4$, and let $u$ be a vertex of least eccentricity $r$. By (a) it is good, and it is not
very good. So $N_j(u)=m_j$ for all $j$. We write $L_j$ for $L_j(u)$. It follows that $|L_j|=2$ for $1\le j\le m$,
where $m=\lfloor\frac{n-1}2\rfloor$. If $n$ is odd, then these are all levels and $r=m$. If $n$ is even, then there is
one more level, with one vertex, and $r=m+1$.

Let $L_1=\{a,b\}$. Let $A$ be the set of all vertices $v\ne u$ with $d(u,v)=1+d(a,v)$, that is, with a shortest path
from $u$ to $v$ through $a$, and define $B$ in the same way with $b$. Every vertex except $u$ is in $A$ or in $B$, and
$a\notin B$, $b\notin A$.

\medskip
\emph{Case 1: some level with two vertices is contained in $A$ or in $B$.} Let $L_j$ be the first such level, and let
$L_j\subseteq A$, say. Then $j\ge2$. A vertex in a later level has a shortest path from $u$ through a vertex of $L_j$,
so it is in $A$, too. For $1\le i<j$ the level $L_i$ is not contained in $A$, but it contains a vertex of $A$, on a
shortest path from $u$ through $a$ to a vertex of $L_j$. So $|L_i\cap A|=1$.

We look at the vertex $a$. A vertex $v\in A$ has the distance $d(u,v)-1$ from $a$, the vertex $u$ has the distance
$1$, and all other vertices $v$ have at most the distance $d(u,v)+1$. If we count $u$ instead of $a$, we get
\[
  N_i(a)\ge\sum_{l=1}^{i-1}|L_l|+|L_i\cap A|+|L_{i+1}\cap A|\qquad(i\ge1).
\]
For $i\le j-2$ the right side is $2(i-1)+1+1=2i$. For $i=j-1$ it is $2(j-2)+1+2=2i+1$. For $i\ge j$ it is
$N_{i+1}(u)=m_{i+1}\ge m_i$. So $a$ is good, and since $m_{j-1}=2(j-1)$, it is very good. This is a contradiction.

\medskip
\emph{Case 2: no level with two vertices is contained in $A$ or in $B$.} Then we can write $L_i=\{a_i,b_i\}$ for $1\le
i\le m$, where $a_i\in A\setminus B$ and $b_i\in B\setminus A$. For $i<m$ the vertex $a_{i+1}$ has a neighbor in
$L_i$. It cannot be $b_i$, because then $a_{i+1}$ would be in $B$. So $a_{i+1}$ is adjacent to $a_i$ and not to $b_i$,
and in the same way $b_{i+1}$ is adjacent to $b_i$ and not to $a_i$. Thus $u$ and the levels with two vertices form a
path
\[
  a_m\cdots a_2a_1\,u\,b_1b_2\cdots b_m ,
\]
and all other edges between these vertices are of the form $a_ib_i$. We call them rungs. If $n$ is even, then there is
one more vertex $z$. It is adjacent to one or both of $a_m$ and $b_m$, and to no other vertex.

If there is no rung, then $G$ is $P_n$ or $C_n$. If $n$ is odd and $a_mb_m$ is the only rung, then $G=C_n$. In all
other cases there is a rung $a_ib_i$ with $i<r$. We show that this is impossible. If $n$ is even, then by symmetry we
may assume that $z$ is adjacent to $a_m$. We look at the vertex $a_i$. It lies on a cycle with the $2i+1$ vertices
$a_i,\dots,a_1,u,b_1,\dots,b_i$. The vertices $a_{i+1},\dots,a_m$, followed by $z$ if $n$ is even, are $p=r-i\ge1$
vertices at distances at most $1,2,\dots,p$ from $a_i$. The vertices $b_{i+1},\dots,b_m$ are $q=m-i$ vertices at
distances at most $2,3,\dots,q+1$ from $a_i$. Here $q$ is $p$ or $p-1$, and $2i+p+q=n-1$. So
\[
  N_j(a_i)\ge\min(2j,2i)+\min(j,p)+\min(j-1,q)\qquad(j\ge1).
\]
For $j=1$ the right side is $3$, and $m_1=2$. For $2\le j\le i$ it is at least $2j$. For $i<j\le p$ it is
$2i+j+(j-1)\ge2j+1$. For $j>i$ and $j>p$ it is $2i+p+q=n-1$. So $a_i$ is very good, a contradiction.
\end{proof}

\section{Gain graphs with the spectral radius of their underlying graph}\label{sec:gain}

\subsection{The question}

A \emph{gain graph} $\Phi=(G,\varphi)$ is a graph $G$ together with a complex number $\varphi(uv)$ of absolute value
$1$ for every edge $uv$ with a direction from $u$ to $v$, such that $\varphi(vu)=\varphi(uv)^{-1}$. If all gains are
$1$ or $-1$, then $\Phi$ is a signed graph. The gain of a cycle with a direction is the product of the gains of its
edges. The gain graph is \emph{balanced} if every cycle has the gain $1$. Let $G$ have no isolated vertices, let $D$
be the diagonal matrix of the degrees, and let $A(\Phi)$ be the Hermitian matrix with the entry $\varphi(uv)$ in row
$u$ and column $v$ for every edge and $0$ elsewhere. The normalized Laplacian of $\Phi$ is
\[
  \LL(\Phi)=I-\NA(\Phi),\qquad\NA(\Phi)=D^{-1/2}A(\Phi)D^{-1/2}.
\]
We write $\LL(G)$ and $\NA(G)$ if all gains are $1$, and $\rho$ for the spectral radius. Kannan, Kumar and Pragada
introduced $\LL(\Phi)$ in \cite{KKP}. (Their formula (3.1) for the single entries, as it is printed, has
$-1/\sqrt{d_ud_v}$ for all edges of $G$ and so loses the gains. The proofs of their Theorems 4.1 and 4.3 use the
matrix above.) We use the numbers of the published version. In the arXiv version the following conjecture is
Conjecture 1.

\begin{conjecture}[{\cite[Conjecture 4.7]{KKP}}]\label{conj:gain}
Let $\Phi=(G,\varphi)$ be a connected gain graph. Then $\rho(\LL(\Phi))=\rho(\LL(G))$ implies that $\Phi$ is balanced.
\end{conjecture}

The converse is true, because a balanced gain graph has the same spectrum as $G$. The authors proved the conjecture
for bipartite graphs $G$ \cite[Theorem 4.8]{KKP}.

\subsection{The answer}

Let $K_4^-$ be the complete graph with the vertices $1,2,3,4$ without the edge between $3$ and $4$. For a gain graph
on $K_4^-$ let $e^{is}$ be the gain of the triangle $1\to3\to2\to1$ and $e^{it}$ the gain of the triangle
$2\to4\to1\to2$. The common edge has opposite directions in these triangles, so $e^{i(s+t)}$ is the gain of the cycle
$1\to3\to2\to4\to1$. All pairs $(s,t)$ occur. The gain graph is balanced if and only if $e^{is}=e^{it}=1$. Let
\[
  \kappa(s,t)=4(\cos s+\cos t)-3\cos(s+t)-5 .
\]

\begin{theorem}\label{thm:gain}
\textup{(a)} We have $\rho(\LL(K_4^-))=\frac53$. For a gain graph $\Phi$ on $K_4^-$ the number $\rho(\LL(\Phi))$ is
smaller than $\frac53$ if $\kappa(s,t)>0$, equal to $\frac53$ if $\kappa(s,t)=0$, and larger than $\frac53$ if
$\kappa(s,t)<0$.

\textup{(b)} Conjecture~\ref{conj:gain} is true if $G$ is a complete graph, and it is true if $G$ has at most one
cycle. So the counterexamples with at most four vertices are the unbalanced gain graphs on $K_4^-$ with
$\kappa(s,t)=0$.

\textup{(c)} No signed graph with at most four vertices is a counterexample, but there is one with five vertices.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\draw (0,1.1) -- (0,-1.1) -- (-1.5,0);
\draw (0,1.1) -- (1.5,0);
\draw[->] (0,1.1) -- (-0.9,0.44);
\draw (-0.9,0.44) -- (-1.5,0);
\draw[->] (0,-1.1) -- (0.9,-0.44);
\draw (0.9,-0.44) -- (1.5,0);
\fill (0,1.1) circle (2pt) (0,-1.1) circle (2pt) (-1.5,0) circle (2pt) (1.5,0) circle (2pt);
\node[above] at (0,1.1) {$1$};
\node[below] at (0,-1.1) {$2$};
\node[left] at (-1.5,0) {$3$};
\node[right] at (1.5,0) {$4$};
\node at (-1.05,0.85) {$e^{is}$};
\node at (1.05,-0.85) {$e^{it}$};
\end{scope}
\begin{scope}[xshift=5.2cm]
\draw[fill=black!12] (0,0) -- (0.6,0.11) -- (1.28,0.26) -- (1.63,0.38) -- (1.81,0.48) -- (1.91,0.58) -- (1.96,0.66) --
(1.99,0.74) -- (2,0.82)
 -- (1.98,0.95) -- (1.93,1.08) -- (1.87,1.2) -- (1.79,1.31) -- (1.71,1.42) -- (1.61,1.52) -- (1.52,1.61) --
(1.42,1.71) -- (1.31,1.79)
 -- (1.2,1.87) -- (1.08,1.93) -- (0.95,1.98) -- (0.82,2) -- (0.74,1.99) -- (0.66,1.96) -- (0.58,1.91) -- (0.48,1.81)
-- (0.38,1.63)
 -- (0.26,1.28) -- (0.11,0.6) -- cycle;
\draw[fill=black!12] (0,0) -- (-0.6,-0.11) -- (-1.28,-0.26) -- (-1.63,-0.38) -- (-1.81,-0.48) -- (-1.91,-0.58) --
(-1.96,-0.66) -- (-1.99,-0.74)
 -- (-2,-0.82) -- (-1.98,-0.95) -- (-1.93,-1.08) -- (-1.87,-1.2) -- (-1.79,-1.31) -- (-1.71,-1.42) -- (-1.61,-1.52) --
(-1.52,-1.61)
 -- (-1.42,-1.71) -- (-1.31,-1.79) -- (-1.2,-1.87) -- (-1.08,-1.93) -- (-0.95,-1.98) -- (-0.82,-2) -- (-0.74,-1.99) --
(-0.66,-1.96)
 -- (-0.58,-1.91) -- (-0.48,-1.81) -- (-0.38,-1.63) -- (-0.26,-1.28) -- (-0.11,-0.6) -- cycle;
\draw[->] (-2.2,0) -- (2.3,0);
\draw[->] (0,-2.2) -- (0,2.3);
\draw (1,0.06) -- (1,-0.06) (2,0.06) -- (2,-0.06) (-1,0.06) -- (-1,-0.06) (-2,0.06) -- (-2,-0.06);
\draw (0.06,1) -- (-0.06,1) (0.06,2) -- (-0.06,2) (0.06,-1) -- (-0.06,-1) (0.06,-2) -- (-0.06,-2);
\node[below] at (2,-0.05) {$\frac\pi2$};
\node[left] at (-0.05,2) {$\frac\pi2$};
\node[right] at (2.3,0) {$s$};
\node[above] at (0,2.3) {$t$};
\end{scope}
\begin{scope}[xshift=9.6cm]
\draw (-1.2,0) -- (0,0) -- (1.1,1) -- (1.1,-1) -- (0,0);
\draw (1.1,1) -- (2.3,0);
\draw[dashed] (1.1,-1) -- (2.3,0);
\fill (-1.2,0) circle (2pt) (0,0) circle (2pt) (1.1,1) circle (2pt) (1.1,-1) circle (2pt) (2.3,0) circle (2pt);
\node[above] at (0,0.05) {$1$};
\node[above] at (1.1,1) {$2$};
\node[below] at (1.1,-1) {$3$};
\node[right] at (2.3,0) {$4$};
\node[above] at (-1.2,0.05) {$5$};
\end{scope}
\end{tikzpicture}
\caption{Left: gain graphs on $K_4^-$, where edges without a label have the gain $1$. Middle: the spectral radius is
smaller than $\frac53$ for $(s,t)$ inside the two loops and equal to $\frac53$ on their boundary. Right: a signed
graph with five vertices, the dashed edge has the gain $-1$.}\label{fig:gain}
\end{figure}

For example, $\kappa(s,t)=0$ if $\varphi(13)=i$, $\varphi(24)=\frac{4+3i}5$ and all other edges have the gain $1$.
Then $\cos s=0$, $\cos t=\frac45$ and $\cos(s+t)=-\frac35$. Another example is $\cos s=\cos t=\frac13$. Up to terms of
order four, $\kappa(s,t)$ is $3st-\frac12(s^2+t^2)$ near $(0,0)$. So two branches of the curve $\kappa=0$ pass through
$(0,0)$, and there are counterexamples with gains arbitrarily close to $1$.

\subsection{The proof}

The matrix $\NA(\Phi)$ is similar to $D^{-1}A(\Phi)$. The absolute values of the entries in a row of $D^{-1}A(\Phi)$
have the sum $1$, so all eigenvalues $z$ of $\NA(\Phi)$ satisfy $-1\le z\le1$. Therefore
$\rho(\LL(\Phi))=1-z_{\min}(\Phi)$, where $z_{\min}(\Phi)$ is the smallest eigenvalue of $\NA(\Phi)$. Let
$\chi_\Phi(z)=\det(zI-\NA(\Phi))$. If we expand the determinant and collect the permutations that belong to the same
subgraph, we get
\begin{equation}\label{eq:sachs}
  \chi_\Phi(z)=\sum_H(-1)^{c(H)}z^{n-|H|}\prod_{v\in H}\frac1{d_v}\prod_C2\operatorname{Re}\varphi(C) .
\end{equation}
Here $H$ runs over all subgraphs of $G$, the empty one included, whose components are cycles or consist of two
vertices and an edge, $c(H)$ is the number of components, and $C$ runs over the cycles among the components of $H$.

\begin{proof}[Proof of \textup{(a)}]
In $K_4^-$ the degrees are $3,3,2,2$. By \eqref{eq:sachs},
\[
  \chi_\Phi(z)=z^4-\frac79z^2-\frac{\cos s+\cos t}9\,z+\frac{1-\cos(s+t)}{18}.
\]
For $s=t=0$ this is $z(z-1)(z+\frac13)(z+\frac23)$, so $\rho(\LL(K_4^-))=\frac53$. In general
$\chi_\Phi(-\frac23)=\frac1{54}\kappa(s,t)$. If $\kappa(s,t)<0$, then $\chi_\Phi$ has a zero below $-\frac23$. Now let
$\kappa(s,t)\ge0$. Then $4(\cos s+\cos t)\ge5+3\cos(s+t)\ge2$, and hence
$\chi_\Phi'(-\frac23)=-\frac1{27}\bigl(4+3(\cos s+\cos t)\bigr)<0$. For $z\le-\frac23$ we have
$\chi_\Phi''(z)=12z^2-\frac{14}9>0$. So $\chi_\Phi$ is strictly decreasing for $z\le-\frac23$. It has no zero below
$-\frac23$, and $-\frac23$ is a zero if and only if $\kappa(s,t)=0$.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
A gain graph without cycles is balanced. Let $G$ have exactly one cycle $C$. If the length of $C$ is even, then $G$ is
bipartite, and the conjecture is true by \cite[Theorem 4.8]{KKP}. Let the length be odd and $\varphi(C)=e^{is}\ne1$.
By \eqref{eq:sachs},
\[
  \chi_\Phi(z)-\chi_G(z)=2(1-\cos s)\,\omega(z)\prod_{v\in C}\frac1{d_v},
\]
where $\omega$ is the characteristic polynomial of the matrix $\NA'$ that arises from $\NA(G)$ if the rows and columns
of the vertices of $C$ are deleted. Let $g=z_{\min}(G)$. The eigenvalues of $\NA'$ are at least $g$. We show that $g$
is not one of them. Otherwise some component $T$ of $G-C$ has an eigenvector for $g$. Since $T$ is a tree, its
spectrum is symmetric, $-g$ is the largest eigenvalue for $T$, and by the theorem of Perron and Frobenius the
eigenvector has no zero entry. We extend it by zeros. Its Rayleigh quotient for $\NA(G)$ is $g$, the smallest possible
value, so it is an eigenvector of $\NA(G)$. But exactly one edge joins $T$ to $C$, and the equation for its end in $C$
says that the entry at its other end is $0$. This is a contradiction. So $\omega(g)$ is not $0$ and has the sign
$(-1)^{n-|C|}=-(-1)^n$, and $\chi_\Phi(g)$ has the same sign. For $z\to-\infty$ the sign of $\chi_\Phi(z)$ is
$(-1)^n$. So $\chi_\Phi$ has a zero below $g$, and $\rho(\LL(\Phi))>\rho(\LL(G))$.

Let $G=K_n$. Then $\NA(\Phi)=\frac1{n-1}A(\Phi)$ and $\rho(\LL(K_n))=\frac n{n-1}$. Suppose that
$\rho(\LL(\Phi))\le\frac n{n-1}$. Then all eigenvalues of $A(\Phi)$ are at least $-1$, and we write them as
$\mu_1-1,\dots,\mu_n-1$ with $\mu_l\ge0$. The trace of $A(\Phi)$ is $0$, and the trace of $A(\Phi)^2$ is $n(n-1)$. So
$\sum_l\mu_l=n$ and $\sum_l\mu_l^2=n(n-1)+n=n^2=\bigl(\sum_l\mu_l\bigr)^2$. Hence only one of the numbers $\mu_l$ is
not $0$, and it is $n$. Then $0$ is an eigenvalue of $\LL(\Phi)$, and $\Phi$ is balanced by \cite[Theorem 4.3]{KKP}.

A connected graph with at least one edge and at most four vertices is a tree, has exactly one cycle, is $K_4$, or is
$K_4^-$. This proves the last sentence of (b).
\end{proof}

\begin{proof}[Proof of \textup{(c)}]
For signed graphs $e^{is}$ and $e^{it}$ are $1$ or $-1$. Since $\kappa(0,\pi)=\kappa(\pi,0)=-2$ and
$\kappa(\pi,\pi)=-16$, there is no signed counterexample on $K_4^-$, and by (b) there is none with at most four
vertices.

Let $G$ have the vertices $1,\dots,5$ and the edges $12,13,23,24,34,15$, see Figure~\ref{fig:gain}. Let the edge $34$
have the gain $-1$ and all others the gain $1$. The triangle $234$ has the gain $-1$, so $\Phi$ is not balanced. The
degrees are $3,3,3,2,1$, and \eqref{eq:sachs} gives
\begin{align*}
  27\chi_G(z)&=27z^5-27z^3-5z^2+4z+1=(3z^2+z-1)(z-1)(3z+1)^2,\\
  27\chi_\Phi(z)&=27z^5-27z^3+z^2+6z-1=(3z^2+z-1)(9z^3-3z^2-5z+1).
\end{align*}
Let $g=-\frac16(1+\sqrt{13})=-0.767\dots$ be the smaller zero of $3z^2+z-1$. It is the smallest zero of $\chi_G$. Let
$h(z)=9z^3-3z^2-5z+1$. Then $h(z)=(3z^2+z-1)(3z-2)-1$, so $h(g)=-1$. Moreover, $h'(z)=27z^2-6z-5>0$ for $z\le g$. So
$h$ has no zero $z\le g$, and $g$ is also the smallest zero of $\chi_\Phi$. Hence
$\rho(\LL(\Phi))=\rho(\LL(G))=1-g=\frac16(7+\sqrt{13})$.
\end{proof}

\section{Programs}\label{sec:programs}

The programs are ancillary files. They are written in Python and need no other packages. There is one program for each
of the Sections~\ref{sec:mad} to~\ref{sec:gain}, and \file{verify.py} runs all four. They use only whole numbers and
fractions, except for the guesses mentioned in Section~\ref{sec:isi}.

\begin{itemize}
\item \file{mad\_product.py}: Theorem~\ref{thm:mad} for all graphs with $3$ to $6$ vertices from the definition, the
same maxima over all sizes $a,b$ and numbers of edges that the proof allows for $n\le60$, the inequalities of the
proof for $n\le400$, and Proposition~\ref{prop:x} for $n\le60000$.
\item \file{isi\_energy.py}: the computation for $n\le96$ in the proof of Theorem~\ref{thm:isi}, the polynomials in
Lemma~\ref{lem:spine}, and the estimate \eqref{eq:diff} for $k\ge31$.
\item \file{distance\_sums.py}: for all connected graphs with $3$ to $6$ vertices, and for $10000$ random ones with
$7$ to $40$ vertices, that vertices of least eccentricity are good and that only paths and cycles have no very good
vertex.
\item \file{gain\_graphs.py}: Theorem~\ref{thm:gain} with Sturm sequences for $676$ pairs of gains on $K_4^-$, for all
signed graphs with at most four vertices, and for examples of complete graphs and graphs with one cycle.
\end{itemize}

The program \file{second\_check.py} shares no code with these four and uses other methods. Among other things, it
computes the energies in Theorem~\ref{thm:isi} from the characteristic polynomials, whose roots it encloses with the
rule of Descartes in whole numbers, and it tests Theorems~\ref{thm:mad} and~\ref{thm:dist} for all graphs with seven
vertices.

\section{Open questions}

\begin{enumerate}
\item What is the limit of $\eta(n)/n$, where $\eta(n)$ is the largest ISI energy of a tree with $n$ vertices, and
which trees attain $\eta(n)$? By Section~\ref{sec:isi} the limit exists and is larger than $1.2948$, whereas the paths
give $4/\pi=1.2732\dots$
\item For which graphs $G$ is Conjecture~\ref{conj:gain} true? By Section~\ref{sec:gain} and \cite{KKP} they include
the bipartite graphs, the complete graphs and the graphs with one cycle.
\item Caro and Tuza \cite[Problem 44]{CT} also ask for the largest product if the edges of $K_n$ are distributed among
more than two graphs. They do not know the largest sum already for three graphs \cite[Problem 48]{CT}.
\end{enumerate}

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author
takes full responsibility for the contents.

\end{document}